\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.96in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={A sharp variance bound from perimeter control and a finite-size test for spin-glass order},pdfauthor={Yan Ru Pei},pdfkeywords={martingale differences, variance, Edwards-Anderson model, spin glass, link overlap, disorder perturbations}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\osc}{osc}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\title{\bfseries A sharp variance bound from perimeter control\\and a finite-size test for spin-glass order}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 12, 2026}
\begin{document}
\maketitle
\begin{center}\small\DOI{10.5281/zenodo.25119675}\end{center}
\begin{abstract}
Suppose that changing independent inputs on any set of sites in a square changes a function by at most the lattice perimeter of the set. For dyadic side \(R\), we prove that the largest possible variance has order \(R^2/\log(2+\log R)\). A martingale argument compares the predictable variances in successive halves of each block. A clipped sum attains the order even under cyclic translation invariance. We apply the upper bound to the loss of mean link overlap under disorder perturbations in the two-dimensional Edwards--Anderson model on free squares at zero field. A sufficient condition for vanishing mean squared site overlap, previously expressed by two successive limits, is equivalent to a test at one explicit noise level per dyadic side. The equivalence holds at every positive finite inverse temperature for independent standard Gaussian couplings and at almost every such inverse temperature for independent fair signs. Whether the loss meets this test at low temperature remains open.
\end{abstract}

\section{Introduction}

Changing the inputs throughout a square of side \(R\) costs at most \(4R\) if the change in the output is bounded by the perimeter. The range bound alone gives variance at most \(4R^2\), the same order as single-site resampling. How much smaller must the variance be if the perimeter bound also holds on smaller squares?

Write \(\Lambda_R=\{1,\ldots,R\}^2\). For \(A\subseteq\Lambda_R\) let \(p(A)\) count the nearest-neighbor edges of \(\mathbb Z^2\) with exactly one endpoint in \(A\), including edges leaving the square. Write \(\osc_A W\) for the supremum of \(|W(x)-W(y)|\) over input pairs agreeing off \(A\). All logarithms are natural and
\[
 \ell(R)=\log(2+\log R).
\]
\begin{theorem}\label{perimeter}
Let \(R\) be a power of two. For independent inputs indexed by \(\Lambda_R\), every measurable real function \(W\) satisfying \(\osc_A W\le p(A)\) for all \(A\) obeys
\[
 \Var W\le C R^2/\ell(R).
\]
For independent fair signs there is such a function with \(\Var W\ge c R^2/\ell(R)\), increasing in each coordinate, odd under global sign reversal and invariant under cyclic translations of the square. The constants \(c,C>0\) are numerical.
\end{theorem}

The upper bound needs only aligned dyadic squares. We expose the inputs in an order that makes each of these squares a consecutive block. Suppose the variance per site is \(v>0\). Choose a block uniformly at a sufficiently large scale. The averages of the predictable variances of the increments over the first and second halves in reveal order differ by at least \(v/4\) with probability at least \(c\exp(-C/v)\). The sum of the mean square changes over scales is bounded. This gives the iterated logarithm. For the lower bound we clip a sum at each scale, keeping the output close enough to the original sum that averaging over translations preserves the variance.

The comparison of surface bounds with bulk fluctuations goes back to Aizenman and Wehr~\cite[Propositions 5.2 and 6.1]{AW}. Dario, Harel and Peled~\cite[Proposition 7.8]{DHP} obtained quantitative control of weighted spatial averages in a partially revealed Gaussian field. Our argument uses an array of predictable variances and requires no spatial consistency of the functions between sizes. Section~\ref{clock} proves a martingale estimate allowing exceptional events, so that unbounded couplings can be used. Section~\ref{lower} gives the examples. Sharpness here concerns the whole class in Theorem~\ref{perimeter}.

\subsection*{A test at one noise level per size}
Consider the nearest-neighbor Edwards--Anderson model on \(\Lambda_L\) with free boundary and zero field. Its Gibbs mass at \(\sigma\in\{-1,1\}^{\Lambda_L}\) is proportional to
\[
 \exp\Big(\beta\sum_{e\in E_L}J_e X_e\Big),\qquad
 X_{\{x,y\}}=\sigma_x\sigma_y,\qquad 0<\beta<\infty,
\]
where \(E_L\) consists of the internal edges. The \(J_e\) are independent standard normals or independent fair signs. Write \(m_e(J)=\av{X_e}_J\) for the Gibbs mean. With \(J'\) an independent copy, use \(J^t=e^{-t}J+\sqrt{1-e^{-2t}}J'\) for Gaussians. For signs, independently on each edge keep \(J_e\) with probability \(e^{-t}\) and use \(J'_e\) otherwise. For \(V=L^2\) put
\begin{equation}\label{loss}
 D_L(t)=\frac1{2V}\sum_{e\in E_L}\E\big(m_e(J)-m_e(J^t)\big)^2
 =\frac1V\E\big(\|m(J)\|^2-m(J)\cdot m(J^t)\big).
\end{equation}
This is the drop in expected link overlap. Each term uses two conditionally independent replicas, with disorders \((J,J)\) and \((J,J^t)\), respectively, and the edge sum is divided by \(L^2\). In the Gaussian case Chatterjee~\cite[Theorems 1.6 and 1.7]{Ch} bounds the mean perturbed bond overlap from below and controls its thermal fluctuations. Here we need the rate of change of its mean near zero noise.

For \(0<t<1\) and sufficiently large dyadic \(R\), respectively, set
\begin{equation}\label{time}
 f(t)=t\log^3(1/t),\qquad
 t_R=\frac{1}{\sqrt{\ell(R)}\,(\log\ell(R))^{3/2}}.
\end{equation}
\begin{theorem}\label{schedule}
For Gaussian couplings at every \(0<\beta<\infty\), and for fair signs at Lebesgue almost every \(0<\beta<\infty\), we have
\begin{equation}\label{equiv}
 \liminf_{t\downarrow0}\frac{\limsup_{L\to\infty}D_L(t)}{f(t)}<\infty
 \quad\Longleftrightarrow\quad
 \liminf_{\substack{R\to\infty\\R\ {\rm dyadic}}}\frac{D_R(t_R)}{f(t_R)}<\infty.
\end{equation}
Either condition implies that two independent Gibbs samples \(\sigma,\tau\) at the same disorder satisfy
\begin{equation}\label{site}
 \lim_{L\to\infty}\E\left\langle
 \left(\frac1V\sum_{x\in\Lambda_L}\sigma_x\tau_x\right)^2
 \right\rangle_J=0.
\end{equation}
\end{theorem}

The implication from the left of~\eqref{equiv} to~\eqref{site} is the site-overlap criterion of~\cite[Theorem 6, equations (12) and (14)]{site}. Expanding the squared site overlap in~\eqref{site} gives \(V^{-2}\sum_{x,y}\E\av{\sigma_x\sigma_y}_J^2\), bounded by the corresponding mean absolute correlation controlled there. The new test requires one common finite bound along an unbounded sequence of dyadic sizes, with the noise fixed by each size. The theorem leaves open whether the condition holds at low temperature, and gives no converse to~\eqref{site}.

Earlier work~\cite[Theorem 3 and Sections 4--6]{pressure} gives a Gaussian limit at fixed positive noise and uses a logarithmic flip ratio for signs. A fixed-noise limit gives no error estimate when the noise tends to zero with size. In Section~\ref{tiles} we cut the large square into independent tiles and bound the conditional variance of the log partition difference on each tile. In Sections~\ref{normal} and~\ref{signs} we pair the centered difference with a derivative of a smoothed observable. For normals this compares the two losses directly. For signs we compare a smoothed exponential and use a pressure derivative at zero noise. Keeping the losses themselves inside the comparison error leaves a term of order \(1/(t\ell(R))\) after absorption. Balancing it with \(f(t)\) gives the schedule in Section~\ref{finish}.

\section{Variation across scales}\label{clock}

Recursively list the four children of each dyadic square in a fixed order, down to single sites. In this order every square in the tree occupies consecutive times. A half of a nonsingleton block means two consecutive children, the first two or the last two.

\begin{proposition}\label{mart}
Let \(d_i\), \(1\le i\le R^2\), be martingale differences for a filtration \((\mathcal F_i)\) indexed by this order. Suppose for some \(a,b,B>0\) that
\begin{align}
 \E\big[e^{a|d_i|}\mid\mathcal F_{i-1}\big]&\le B,\label{mom}\\
 \Prob\left(\left|\sum_{i\in H}d_i\right|>Bm\right)&\le B e^{-bm}\label{surf}
\end{align}
for every \(i\) and every block \(H\) of side \(m\) in the tree, respectively. Then
\[
 \E\left(\sum_i d_i\right)^2\le C R^2/\ell(R),
\]
where \(C\) depends only on \(a,b,B\).
\end{proposition}

The second bound is unconditional. For bounded martingale increments, Freedman's lower estimate for crossing before a given amount of predictable variation~\cite[Corollary (1.10)]{Fr} gives the exponential scale used below. We give the local argument with~\eqref{mom} and the exceptional event in~\eqref{surf}.

\begin{proof}
Write \(q_i=\E[d_i^2\mid\mathcal F_{i-1}]\). By~\eqref{mom}, \(0\le q_i\le C_0\) for a constant \(C_0\ge1\). By orthogonality it suffices to bound
\[
 v=R^{-2}\sum_i\E q_i,
\]
which we assume positive. For each dyadic \(m\ge2\) up to \(R\), choose a uniform block of side \(m\) independently of the process and reveal the choice at time zero. Let \(A,D\) be the averages of the \(q_i\) on its first and second halves, respectively. With the choice included in the expectation,
\begin{equation}\label{tel}
 \E[(A+D)/2]=v,\qquad
 \delta_m=\E(A-D)^2,\qquad \sum_m\delta_m\le4C_0^2.
\end{equation}
Indeed, for each realization of the array, the spatial mean square of block averages increases by the block average of \((A-D)^2/4\) on refining from blocks to halves. Refining into the four children can only increase it further. The increases telescope.

We show that for constants independent of \(m,v\),
\begin{equation}\label{change}
 m\ge C_1(1+v^{-2})\quad\Longrightarrow\quad \delta_m\ge c e^{-C/v}.
\end{equation}
If \(\delta_m\ge v^2/4\) this holds already. Otherwise \(\E A\ge3v/4\) by~\eqref{tel} and Cauchy--Schwarz. The event \(U=\{A\ge v/2\}\) has probability at least \(v/(4C_0)\) and is known before the second half begins.

Over the second half only, set
\[
 Z=\frac1m\sum_i d_i,\qquad \lambda=K/v,\qquad
 M=\exp\left(\lambda Z-\sum_i\log\E[e^{\lambda d_i/m}\mid\mathcal F_{i-1}]\right).
\]
Choose \(K\) large, then \(C_1\) large in terms of \(K\) and the constants in the hypotheses. For \(|s|\le a/2\) sufficiently small, the conditional log moment generating function at \(s\) is \(s^2q_i/2+O(|s|^3)\), uniformly by Taylor's formula and~\eqref{mom}. It is nonnegative by Jensen's inequality. Applying the expansion with \(s=\lambda/m\) and \(2\lambda/m\) gives
\begin{equation}\label{tilt}
 \log M\le\lambda Z-\lambda^2D/4+C\lambda^3/m,\qquad
 \E M^2\le e^{C\lambda^2},\qquad \E[M\mathbf1_U]=\Prob(U).
\end{equation}
For the second estimate, the conditional second moment of each factor is at most \(\exp(C\lambda^2/m^2)\). Iterate over \(m^2/2\) factors. The last equality follows by the same iteration with conditional means one, for each fixed choice of block.

Let \(G\) be the event that the two child sums in this half each have absolute value at most \(Bm/2\). Then \(|Z|\le B\) on \(G\). By~\eqref{surf} and~\eqref{tilt},
\[
 \E[M\mathbf1_{G^c}]\le e^{C\lambda^2}\sqrt{2B}\,e^{-bm/4}
 \le \Prob(U)/4,
\]
increasing \(C_1\) if necessary, since \(0<v\le C_0\). On \(G\cap\{D\ge v/4\}\),
\[
 \log M\le\lambda\left(B-K/16+C\lambda^2/m\right)\le-\log4.
\]
Here \(\lambda\ge K/C_0\) and \(\lambda^2/m\le K^2/C_1\). On the rest of \(G\) we use \(M\le e^{\lambda B}\). The last identity in~\eqref{tilt} now gives
\[
 \Prob(U\cap\{D<v/4\})\ge \tfrac12 e^{-\lambda B}\Prob(U).
\]
On this event \((A-D)^2\ge v^2/16\). This proves~\eqref{change} after absorbing a factor \(v^3\) into the exponential.

By~\eqref{tel} there are at most \(C e^{C/v}\) levels satisfying the size requirement in~\eqref{change}. There are at most \(C+C\log(1+1/v)\) smaller levels. Thus \(\log R\le C e^{C/v}\), giving \(v\ell(R)\le C\).
\end{proof}

To obtain the upper bound of Theorem~\ref{perimeter}, expose the independent inputs in the indicated order and take the Doob differences of \(W\). The sum on a block is the change in conditional expectation from just before to just after its revelation. Averaging over future inputs and resampling that block bounds this change by \(4m\). This proves both hypotheses of Proposition~\ref{mart}, using singleton blocks for~\eqref{mom}.

\section{Clipping at every scale}\label{lower}

\begin{proof}[Proof of the lower bound in Theorem~\ref{perimeter}]
Write \(R=2^n\) and \(s^2=1/(4\log(8(n+1)))\). At each leaf take the input sign times \(s\). At a parent of side \(m\) add the four child values and clip the result to \([-m,m]\). Denote the root output by \(W^*\) and average \(W^*\) over all cyclic translates of the input to obtain \(\overline W\). This preserves monotonicity and oddness.

Changes in one aligned \(m\)-square cost at most \(2m\) since clipping at each ancestor is 1-Lipschitz. Let \(C'\) be a nearest-neighbor component of a set \(A\) before translation. Write \(k\) for the larger of its two coordinate spans, counting both endpoints, and choose the smallest dyadic \(m\ge k\). Under any translation modulo \(R\), each projection lies in a cyclic interval of length at most \(m\), meeting at most two aligned intervals of length \(m\). The component therefore meets at most four blocks and costs at most \(8m\le16k\) by successive replacement. Connectivity gives at least \(k\) occupied rows or columns, each contributing two edges to the perimeter. Thus \(p(C')\ge2k\). Perimeters add over components, so \(\osc_A\overline W\le8p(A)\).

For a node of side \(m\) let \(X\) be its output divided by \(m\) and \(Y\) the sum of all its leaf values divided by \(m\). The law of \(X\) is symmetric with \(\E e^{\lambda X}\le e^{\lambda^2s^2/2}\). This holds at a leaf by the bound on \(\cosh\). The normalized sum \(Z\) before clipping at a parent is half the sum of four independent normalized child outputs and has the same bound. Clipping \(Z\) to \([-1,1]\) only decreases the expectation of \(\cosh(\lambda Z)\). Integrating the resulting tail estimate gives
\[
 \|X-Z\|_2^2\le\E(Z^2-1)_+
 \le\int_1^\infty 2e^{-u/(2s^2)}\,du=4s^2e^{-1/(2s^2)}.
\]
The difference \(Z-Y\) is half the sum of four independent centered child errors, so its \(L^2\) norm equals that of one child error. By the triangle inequality the root error is at most \(2ns e^{-1/(4s^2)}\le s/4\). All translates share the very same \(Y\) at the root and \(\|Y\|_2=s\). Consequently \(\|\overline W/R-Y\|_2\le s/4\). Taking \(W=\overline W/8\) proves the lower bound.
\end{proof}

\paragraph{A gauge-invariant example.}
On a free square of side \(R+1\) with independent fair bond signs, apply the preceding \(W\) to the \(R^2\) products around unit faces. These are independent fair signs since any nonempty family of faces has a topmost horizontal edge appearing exactly once, so its product has mean zero. The variance is unchanged. Each face product is invariant under \(J_{xy}\mapsto s_xs_yJ_{xy}\) for arbitrary vertex signs \(s_x\).

Assign up and right edges to their tails. Changing the assigned edges at sites of \(A\) affects only faces with lower left corner in the union of \(A,A-(1,0),A-(0,1)\), intersected with the face domain. Intersecting with a rectangle cannot increase perimeter, as the number of occupied runs in each row and column cannot increase. By subadditivity the containing set has perimeter at most \(3p(A)\). This gives the same order under gauge invariance, without representing the example as a Gibbs free energy.

\section{Conditional variance on a tile}\label{tiles}

Fix \(2\le R\le L\) with \(R\) dyadic. In \(\Lambda_L\) retain only internal edges of \(\lfloor L/R\rfloor^2\) disjoint \(R\)-squares in a regular tiling from one corner. Isolate the remaining sites. Write \(F=\log Z_L\) for the original log partition function and \(F_0\) for the one with these deletions. Put
\[
 \alpha=R^2\lfloor L/R\rfloor^2/V,\qquad
 \eta=1/R+R/L,\qquad \varepsilon=1/\ell(R).
\]
We have \(1-\alpha\le2R/L\) and at most \(C V\eta\) deleted edges by counting seams and uncovered sites. For each tile \(Q\) with internal edges \(I=I(Q)\), let \(\E_I\) integrate over those couplings only.

\begin{lemma}\label{tile}
For either coupling law and arbitrary fixed couplings outside \(I\),
\[
 \E_I\big[(F-F_0)-\E_I(F-F_0)\big]^2\le C\beta^2 R^2\varepsilon
\]
with a numerical constant \(C\).
\end{lemma}
\begin{proof}
Summing over exterior spins gives a fixed positive weight on the outermost layer of \(Q\) in the first system and a constant weight in the second. Write \(W=(F-F_0)/\beta\). Group the edges of \(I\) by their tails when directed up or right, allowing empty groups. Expose these independent groups in the order of Proposition~\ref{mart}. In each coordinate \(W\) is 2-Lipschitz, since a derivative of either log partition function is \(\beta\) times a spin product mean. Resampling a group and averaging future inputs therefore bounds the absolute Doob difference by twice the sum of the absolute couplings in the group plus twice its expectation. This gives~\eqref{mom} for either law.

For a block \(H\subseteq Q\) of side \(m\), delete in both systems the edges between \(H\) and \(Q\setminus H\), and all edges within \(H\) incident to the outermost layer of \(Q\). This deletes at most \(Cm\) edges, all in \(I\). The remaining part of \(H\) off the layer has an identical isolated partition factor in the two systems. Couplings from outside \(Q\) can still affect the layer. The modified difference \(W'\) is independent of the inputs assigned to \(H\), and
\[
 |W-W'|\le 2\sum_{e\ {\rm deleted\ at\ this\ step}}|J_e|.
\]
The conditional expectations of \(W'\) before and after exposing \(H\) agree. By conditional Jensen's inequality the exponential moment of either conditional expectation of \(|W-W'|\) is at most \(e^{Cm}\) at a fixed positive argument, under the law of the internal couplings. Exponential Markov bounds at a sufficiently large multiple of \(m\) prove~\eqref{surf} for the block sum. Proposition~\ref{mart} finishes the proof.
\end{proof}

\section{Comparing Gaussian losses}\label{normal}

\begin{proposition}\label{gauss}
For standard normal couplings and \(0<t\le1\),
\begin{equation}\label{T}
 |D_L(t)-D_R(t)|\le C_\beta
 \left(\eta+\sqrt{\varepsilon\left(1+\frac{D_L(t)+D_R(t)}t\right)}\right).
\end{equation}
In particular \(D(t)=\lim_{L\to\infty} D_L(t)\) exists at each such \(t\).
\end{proposition}
\begin{proof}
Use the fields \(m=\nabla F/\beta\), \(m_0=\nabla F_0/\beta\), so \(m_0\) is zero on deleted edges and \(\nabla W=m-m_0\) for \(W=(F-F_0)/\beta\). For a smooth field \(u\) write \(u_I\) for its restriction and define its Gaussian divergence on \(I\) by
\[
 \delta_I u=\sum_{e\in I}(J_eu_e-\partial_e u_e).
\]
For the fields below all functions and needed derivatives have at most polynomial growth in finite volume. Gaussian integration by parts gives \(\E_I\delta_Iu=0\) and
\begin{align*}
 \E(\nabla_I W\cdot u_I)&=\E[(W-\E_I W)\delta_Iu],\\
 \E(\delta_Iu)^2&=\E\|u_I\|^2+
 \sum_{e,g\in I}\E[(\partial_e u_g)(\partial_g u_e)].
\end{align*}
The second identity follows by differentiating the divergence, since \(\partial_e\delta_Iu=u_e+\delta_I(\partial_e u)\) for \(e\in I\). Bound the last sum above by the sum of squared derivatives. Cauchy--Schwarz on each tile and then over tiles gives, by Lemma~\ref{tile},
\begin{equation}\label{div}
 \frac1V\left|\sum_Q\E(\nabla_I W\cdot u_I)\right|
 \le C\sqrt\varepsilon
 \left(\frac1V\E\big[\|u\|^2+\|\nabla u\|_{\rm F}^2\big]\right)^{1/2},
\end{equation}
where the subscript \({\rm F}\) denotes the Frobenius norm. This requires no independence between the centered differences for different tiles.

First take \(u=J\) in~\eqref{div}. On retained edges
\(\E J_e m_e=\beta(1-\E m_e^2)\), and likewise for \(m_0\). Thus the difference of expected squared norms per site costs \(C_\beta\sqrt\varepsilon\) on retained edges and at most \(C\eta\) on the rest.

For the perturbed overlap let \(P_t g(J)=\E[g(J^t)\mid J]\). By self-adjointness,
\[
 \E[m\cdot P_t m-m_0\cdot P_t m_0]
 =\E[\nabla W\cdot P_t(m+m_0)].
\]
Deleted edges cost at most one each. On retained edges use~\eqref{div} with \(u=P_t(m+m_0)\). Its squared norm per site is bounded. For a scalar component \(g\) the orthonormal Hermite expansion gives
\[
 \E\|\nabla P_tg\|^2\le t^{-1}\E[g^2-gP_tg],
\]
since at total degree \(k\) the multipliers satisfy \(k e^{-2tk}\le (1-e^{-tk})/t\). Here smoothing multiplies a Hermite coefficient by \(e^{-tk}\), and differentiation lowers each coordinate degree with the square root of that degree as factor. Summing for \(m,m_0\) bounds the normalized derivative term by \(2(D_L(t)+\alpha D_R(t))/t\). The loss of the tiled field per original site is \(\alpha D_R(t)\), by independence of the tiles. As \(0\le D_R(t)\le2\) by the same expansion, this proves~\eqref{T}. At fixed \(t>0\) in the stated range, the gap between the limit superior and limit inferior is bounded by twice the limiting right side with both losses replaced by 2. Send \(R\) to infinity.
\end{proof}

\section{Comparing fair signs}\label{signs}

Write \(T_s g(J)=\E[g(J^s)\mid J]\) for sign refreshment. For reversal \(J^e\) of edge \(e\) write \(\Delta_e g=g(J^e)-g(J)\) and \(\xi_e=\Delta_e F\). The flip identity is
\begin{equation}\label{flip}
 e^{\xi_e}=\cosh(2\beta)-\sinh(2\beta)J_e m_e,\qquad |\xi_e|\le2\beta.
\end{equation}
Pad the up and right edge positions missing from the square by \(\xi_e=0\), for two positions per site. Define
\[
 G_L(t)=V^{-1}\sum_{e\ {\rm padded}}\E\exp(T_{t/2}\xi_e),\qquad
 B_L(t)=G_L(0)-G_L(t),
\]
where the sum includes actual edges. The exponential after smoothing, as in~\cite{pressure}, lets us use a discrete derivative of the log partition function.

\begin{lemma}\label{ratio}
For \(L\ge2\) and \(t>0\),
\begin{equation}\label{compar}
 c_\beta D_L(t)\le B_L(t)\le C_\beta D_L(t)
\end{equation}
with \(c_\beta>0\).
\end{lemma}
\begin{proof}
Use Walsh characters \(\chi_A=\prod_{e\in A}J_e\) and write \(F_A=\E F\chi_A\). Flipping all signs incident to a vertex and changing the corresponding spin leaves \(F\) invariant. Thus \(F_A=0\) unless every vertex has even degree in \(A\), so nonempty contributing sets have \(|A|\ge4\). Put \(T=T_{t/2}\). Conditional Taylor bounds using \(e^{-2\beta}\le\exp''(x)\le e^{2\beta}\) on the range of~\eqref{flip} give
\begin{equation}\label{deficit}
 B_L(t)\asymp_\beta V^{-1}\sum_e\E[\xi_e^2-(T\xi_e)^2]
 =\frac4V\sum_A |A|(1-e^{-t|A|})F_A^2.
\end{equation}
Here \(\asymp_\beta\) means comparison in both directions by positive constants depending only on \(\beta\). The identity uses the multipliers \(-2\mathbf1_{\{e\in A\}}\) of \(\Delta_e\) and \(e^{-s|A|}\) of \(T_s\).

Let \(D_{\rm ext}\) denote~\eqref{loss} with the edge \(e\) itself kept fixed in each summand. The Walsh expansion of \(m_e\) gives
\[
 0\le D_L(t)-D_{\rm ext}(t)\le 2(1-e^{-t}).
\]
Indeed a term involving \(e\) gains at most \(1-e^{-t}\) in the loss multiplier and \(\E m_e^2\le1\). With \(J_e\) fixed, differences of \(m_e\) are comparable in absolute value to differences of \(\xi_e\) by~\eqref{flip}. Consequently \(D_{\rm ext}\) is comparable to the last expression in~\eqref{deficit} with \(1-e^{-t(|A|-1)}\) in place of \(1-e^{-t|A|}\) for nonempty \(A\). These factors are comparable since \(|A|\ge4\).

To absorb the remaining error, fix an edge \(e\) and the three other edges \(P\) of a unit face containing it. Omit these four interactions and denote the resulting expectation by \(\av{\cdot}_*\). On restoring just \(P\), the mean of \(X_e\) is \(a=N/H\), where with \(\theta=\tanh\beta\),
\[
 H=\left\langle\prod_{g\in P}(1+\theta J_g X_g)\right\rangle_*\le(1+\theta)^3,\qquad
 N=\left\langle X_e\prod_{g\in P}(1+\theta J_g X_g)\right\rangle_*.
\]
The coefficient of \(\chi_P\) in \(N\) is \(\theta^3\), since the product of the four spin products equals one. Thus \(\E a^2\ge\theta^6/(1+\theta)^6\). After restoring \(e\) we have \(\xi_e=-2J_e\operatorname{arctanh}(\theta a)\), so \(\E\xi_e^2\ge4\theta^8/(1+\theta)^6\). Every edge belongs to such a face and \(|E_L|\ge V\). The exterior comparison therefore gives \(D_{\rm ext}(t)\ge c_\beta(1-e^{-3t})\), as required.
\end{proof}

\begin{proposition}\label{sign}
For fair signs at every \(0<\beta<\infty\) and \(0<t\le1\),
\begin{equation}\label{V}
 |G_L(t)-G_R(t)|\le C_\beta
 \left(\eta+\sqrt{\varepsilon\,\frac{D_L(t)+D_R(t)}t}\right).
\end{equation}
Thus \(G_L(t)\) converges for each such \(t\).
\end{proposition}
\begin{proof}
Use \(T=T_{t/2}\), \(F_1=F\) and the tiled \(F_0\), and put \(\xi_{j,e}=\Delta_e F_j\), \(j=0,1\). On actual edges set
\[
 a_e=\int_0^1\exp\big(\theta T\xi_{1,e}+(1-\theta)T\xi_{0,e}\big)\,d\theta,
 \qquad u_e=T a_e.
\]
For a tile with internal edges \(I\) self-adjointness of \(T\) and \(\Delta_e\) gives
\[
 \E\sum_{e\in I}\big(e^{T\xi_{1,e}}-e^{T\xi_{0,e}}\big)
 =\E\sum_{e\in I} a_e T\Delta_e(F-F_0)
 =\E[(F-F_0)Y_I],\qquad Y_I=\sum_{e\in I}\Delta_e u_e.
\]
The conditional mean \(\E_I Y_I\) vanishes by sign symmetry. The Walsh coefficient of \(Y_I\) on \(A\) is \(-2\sum_{e\in I\cap A}\widehat u_e(A)\). Thus
\begin{align*}
 \E Y_I^2
 &\le4\sum_{e\in I}\sum_A |A|\widehat u_e(A)^2
 =\sum_{e\in I}\sum_{g\in E_L}\E(\Delta_g u_e)^2\\
 &\le C_\beta\sum_{j=0}^1\sum_{e\in I}\sum_{g\in E_L}\E(\Delta_g T\xi_{j,e})^2 .
\end{align*}
The last step uses commutation with flips, contraction of \(T\) and the Lipschitz bound for the exponential on \([-2\beta,2\beta]\). For a scalar \(\xi\) in this interval,
\begin{align*}
 \sum_g\E(\Delta_g T\xi)^2
 &=4\sum_A |A| e^{-t|A|}\widehat\xi(A)^2\\
 &\le(4/t)\E[\xi^2-(T\xi)^2]
 \le(C_\beta/t)\E[e^\xi-e^{T\xi}].
\end{align*}
The last inequality is the conditional Taylor bound in~\eqref{deficit}. Summing over tiles gives
\[
 \sum_Q\E Y_I^2\le (C_\beta V/t)(B_L(t)+\alpha B_R(t)),
\]
since omitted terms of the original deficit are nonnegative and the tiled deficit vanishes on omitted edges. Pair each \(Y_I\) with \(F-F_0\) centered over \(I\). Lemma~\ref{tile}, Cauchy--Schwarz over tiles and~\eqref{compar} give the square root term in~\eqref{V} after division by \(V\). Deleted edges cost \(O_\beta(\eta)\). The padded average for the tiled model is \(\alpha G_R(t)+2(1-\alpha)\), which differs from \(G_R(t)\) by \(O_\beta(R/L)\). This proves~\eqref{V}. Boundedness of both losses and then \(R\to\infty\) give convergence as in Proposition~\ref{gauss}.
\end{proof}

\subsection*{The zero-noise term}
In the sign model put \(p_L(b)=L^{-2}\E\log Z_L(b)\), where \(b\) is the inverse temperature. Counting missing positions in~\eqref{flip} gives
\begin{equation}\label{zero}
 G_L(0)=2\cosh(2\beta)-\sinh(2\beta)p_L'(\beta)+2(1-\cosh(2\beta))/L.
\end{equation}
For every integer \(R\ge2\) and \(b>0\), tiling gives existence of \(p(b)=\lim_L p_L(b)\) and
\[
 0\le p(b)-p_R(b)\le 2b/R .
\]
Indeed adding an independent centered interaction increases the expected log partition function by convexity and costs at most \(b\). At fixed \(R\) the fraction of uncovered sites vanishes as \(L\to\infty\) and the number of seam edges per site tends to \(2/R\). The resulting bounds on the limit inferior and superior agree as \(R\to\infty\).

The right derivative \(p'_+\) of the convex limit is monotone and locally bounded. At Lebesgue almost every \(\beta>0\) it has a finite derivative, hence is continuous there and \(p\) is differentiable there. Fix such a \(\beta\). The two secants of \(p\) to the right and left with step \(h>0\) differ from \(p'(\beta)\) by \(O_\beta(h)\), by comparison with \(p'_+(\beta\pm h)\). Bracketing \(p_R'(\beta)\) by the corresponding finite-volume secants costs an additional \(O_\beta(1/(Rh))\). Taking \(h=R^{-1/2}\) at large \(R\) gives
\[
 |p_R'(\beta)-p'(\beta)|\le C_\beta R^{-1/2}.
\]
By~\eqref{zero} and Proposition~\ref{sign}, \(B(t)=\lim_L B_L(t)\) exists at these temperatures for \(0<t\le1\). This argument does not require convergence of \(D_L(t)\) for signs.

\section{Choosing the noise level}\label{finish}

\begin{proof}[Proof of Theorem~\ref{schedule}]
Write \(H_R(t)=D_R(t)\) for Gaussians and \(H_R(t)=B_R(t)\) for signs, with \(H(t)\) the respective limit. In the sign case use the temperatures from the preceding paragraph. Put \(D^*(t)=\limsup_L D_L(t)\). In either case
\[
 H_R(t)\asymp_\beta D_R(t),\qquad H(t)\asymp_\beta D^*(t).
\]
Let \(L\to\infty\) with \(R,t\) fixed in~\eqref{T} or~\eqref{V}, using~\eqref{compar} and the rate for~\eqref{zero} in the sign case. Both estimates give
\[
 |H(t)-H_R(t)|\le C_\beta\left(
 R^{-1/2}+\sqrt\varepsilon+
 \sqrt{\frac\varepsilon t\big(H(t)+H_R(t)\big)}\right).
\]
Young's inequality bounds the last term including its constant by \((H(t)+H_R(t))/4+C_\beta\varepsilon/t\). Each quantity is thus bounded by a constant times the other plus
\[
 C_\beta\big(R^{-1/2}+\sqrt\varepsilon+\varepsilon/t\big).
\]
At \(t=t_R\) in~\eqref{time} this is \(O_\beta(f(t_R))\), since \(\log(1/t_R)\sim(\log\ell(R))/2\). This proves the equivalence with the left side of~\eqref{equiv} restricted to the scheduled times.

Finally, \(D^*(t)\) is nondecreasing by the Hermite or Walsh expansion in each finite square. Consecutive scheduled times decrease to zero with ratio tending to one. Round each time in a sequence witnessing the left side of~\eqref{equiv} down to the largest scheduled time below or equal to it. The numerator cannot increase and the denominators are asymptotically equivalent. This proves~\eqref{equiv}. The implication to~\eqref{site} now follows from the cited criterion.
\end{proof}

\end{document}